\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.05in,bottom=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{sea}{RGB}{0,92,89}
\definecolor{ink}{RGB}{21,47,66}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Scalar exchange in the seven-reading Gaussian geometry},
  pdfauthor={Michael J Reale, Ph.D.},
  pdfsubject={Graviterra. Rank and reconstruction of scalar actions.}]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}

\newcommand{\cu}{\mathcal U}

\newcommand{\gph}{\operatorname{gr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\cc}{\mathfrak c}
\newcommand{\modu}[1]{\textsf{\small #1}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textcolor{sea}{\textbf{#1}}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\A}{\mathcal A}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\color{sea}\small GRAVITERRA \qquad MATHEMATICS \qquad 23 DECEMBER 2026\par}
\vspace{15pt}
{\color{ink}\LARGE\bfseries Scalar exchange in the seven-reading\\[4pt] Gaussian geometry\par}
\vspace{12pt}
{\large Michael J Reale, Ph.D. \quad {\small AI assistance from ChatGPT Astra}\par}
\vspace{4pt}
{\itshape Graviterra\par}
\end{center}

\begin{abstract}
We study a rational vector space carrying a ranked family of subspaces
obtained from weighted cuts of exterior tensor powers over $\Z/2^N\Z$.
The difference between the tensor shear $U$ and any ordinary $2$-adic
multiplier is bijective. Yet outside a countable set of multipliers, a
rational linear involution interchanges the two operators and fixes
each observed subspace setwise, simultaneously in every finite arity.
It commutes with all $168$ frame permutations. The proof uses a sharp
summable error estimate for projected linear systems and a lifting
argument on the original vectors. We characterize the orbit of $U$
among operators with arithmetic graphs by prediction on observable
quotients, and give countably many scalar tests for exchange.
\end{abstract}

\section{What can the observations identify?}

An operator may fix a family of subspaces for two quite different reasons.
It may be an ordinary scalar, or it may move vectors across only a
negligible part of each boundary used to define those subspaces.
Can the family itself distinguish these explanations? The answer in the
model below is negative even if every subspace carries its own label.

Fix a free ultrafilter $\cu$ on the positive integers. Section~\ref{sec:model}
defines the rational space $W$, its full arithmetic diagram $\cH$, and
the observed subdiagram $\cD$. A diagram specifies subspaces in each
finite power of $W$. Its rank $r$ is real valued, with $r(W)=1$.
For $T$ acting on $W$, write $T^{[k]}$ for its coordinatewise action on
$W^k$. Define
\[
 G_{\cD}=\{g\in\GL_{\Q}(W): g^{[k]}P=P
                      \ \text{for every }k\text{ and }P\in\cD_k\}.
\]
The algebra $\A_{\cH}$ consists of operators whose graphs belong to
$\cH_2$. We write $M_c$ for the ordinary multiplier attached to
$c\in\Q_2$. The shear $U$ is induced by $v\mapsto v+2f$ in every tensor
slot. Both have arithmetic graphs.

\begin{theorem}[Scalar exchange]\label{thm:exchange}
For every choice of $\cu$ the following assertions hold.
\begin{enumerate}
\item For each $c\in\Q_2$, $U-M_c$ is bijective. In particular
$\rk(U-M_c):=r(\im(U-M_c))=1$. The same holds in place of $M_c$ for
any operator with observed graph or any central element of $\A_{\cH}$.
\item There is a countable set $E\subset\Q_2$ such that for each $c\notin E$
there is a single $J\in G_{\cD}$ satisfying
\[
                 J^2=I,\qquad JUJ=M_c,\qquad JM_cJ=U .
\]
It commutes with all frame selectors, including the regular action of
$\GL(3,\F_2)$. On the rank-closed diagram generated by $\cD$ and the two
graphs it implements their interchange isometrically.
\item In $\A_{\cH}$ the operator $M_c$ is central and $U$ is noncentral.
In $J\A_{\cH}J^{-1}$ these roles reverse. Both arithmetic presentations
induce exactly the same labelled subspaces and ranks on $\cD$.
\end{enumerate}
\end{theorem}

Thus the original scalar action cannot be selected canonically from
these observations. The two arithmetic presentations are isomorphic by
construction. The question answered here is whether the observations
pick out the original action \emph{on the given vectors}. The involution
is rational linear. It cannot be $\Q_2$-linear, since it moves $M_c$.
Nor does it move any rational multiplier. We will characterize the
exceptional set $E$ exactly in Section~\ref{sec:orbit}.

\topic{Context.}
The seven nonzero linear forms on three binary coordinates motivate the
choice of frames in the seven-reading construction~\cite{seven}.
Our observation family includes independent choices of adapted frames
in each component, and so contains the covariant cuts of that construction.
The name Gaussian refers to the signed weights and their square-root
normalization. Our proof uses a concentration bound, without assuming a
limit law for joint filtrations or any existence theorem for a global
arithmetic object.

Pure transcendence phenomena in ranked rings have a long history.
Halperin~\cite{halperin} proved the existence in each continuous ring
of an element on which every monic polynomial with central coefficients
takes an invertible value. For polynomial matrices with Sylvester rank,
Jiang and Li~\cite[Proposition 9.6]{jl} prove convergence along distinct
scalar specializations. Here we need a prescribed operator, a quantitative
estimate for projected tests on changing domains, and an actual change
of vectors fixing the entire observed family. The proof separates the
rank argument from this last lifting step.

\section{The space and its observed subspaces}\label{sec:model}

At depth $N\ge1$ set
\[
 R_N=\Z/2^N\Z,\quad m=2N^4,\quad
 B_N=\bigwedge\nolimits^* R_N^3,\quad
 \Gamma=\GL(3,\F_2),\quad
 E_N=\prod_{\gamma\in\Gamma} B_N^{\otimes_{R_N} m}.
\]
We have $|\Gamma|=(8-1)(8-2)(8-4)=168$. The space $E_N$ is free of
rank $168\cdot 8^m$ over $R_N$. Let $\Omega_N=E_N^N$. Take all sequences
of arbitrary functions $x_N:\Omega_N\to E_N$, with pointwise addition.
Factor out those for which
\[
             \lim_{\cu}\frac{\log|\im x_N|}{\log|E_N|}=0.
\]
This is a subgroup by the product bound for the size of a sum of two
images. Write $W$ for the quotient and $[x]$ for a class. The same
criterion applies to tuples of any fixed finite length, since
the size of a joint image lies between the largest size of a coordinate
image and the product of those sizes.

\subsection{Rank and arithmetic labels}
For submodules $P_N\le E_N^k$ write $\widehat P$ for the set of tuples
admitting representatives with values in $P_N$ at every depth. These
sets are the arithmetic labels $\cH_k$, with
\[
       r(\widehat P)=\lim_{\cu}\frac{\log |P_N|}{\log |E_N|},
 \qquad d(A,B)=r(A)+r(B)-2r(A\cap B).
\]
Here and below the tuple index sets may be arbitrary finite sets.

\begin{lemma}\label{lem:rank}
The arithmetic labels are rational subspaces. Their rank is
strictly increasing under proper inclusion and satisfies modularity
and rank-nullity for maps with arithmetic graphs. In each arity the
metric $d$ is complete. Decreasing sequences have their literal
intersection as metric limit. Every family of cosets of arithmetic labels
in fixed arity with the finite intersection property has a common point.
\end{lemma}

\begin{proof}
Membership of $[x]$ in $\widehat P$ is equivalent to the normalized logarithm
of the number of cosets of $P_N$ attained by $x_N$ tending to zero along
$\cu$. Indeed one can subtract a chosen representative for each attained
coset. Conversely any negligible correction attains only negligibly
many cosets in this sense. Hence $\widehat P\subseteq\widehat Q$ exactly
when
\[
         \lim_{\cu}
         \frac{\log [P_N:P_N\cap Q_N]}{\log |E_N|}=0 .
\]
For necessity use functions covering $P_N$, possible once $N\ge k$.
This gives well-defined rank and strictness. The coset test gives
intersections, and pointwise witnesses give sums and coordinate
projections. Finite subgroup order identities give modularity and
the projection formula. Applying the latter to a graph gives
rank-nullity. The graph of every stagewise homomorphism is arithmetic,
since composing an error with a homomorphism cannot enlarge its image.

A nonzero integer $a$ acts with kernel and cokernel of normalized
logarithmic size at most $v_2(a)/N$. This yields an injection on $W$
by counting each fibre and a surjection by subtracting representatives
for the attained cokernel classes before lifting. The same argument on
each $P_N$ works in arity $k$ with bound $k v_2(a)/N$, by bounding the
kernel inside $E_N^k$. Thus the rational action exists and preserves
all labels. Swapping graph coordinates supplies inverse graphs.
The same proof applies to a nonzero compatible sequence of $2$-adic
integer residues, using its finite valuation. Taking fractions gives
the action $c\mapsto M_c$ of $\Q_2$. Its multipliers commute with every
arithmetic operator because every arithmetic graph is stable under
coordinatewise multiplication.

For completeness, the metric is the ultralimit of the corresponding
finite distances by the intersection formula. A Cauchy sequence has a
subsequence $(P^j)_{j\ge1}$ with successive distances below $2^{-j}$.
At depth $N$ use the last label in the longest initial segment of length
at most $N$ on which all successive stage distances satisfy these bounds.
The segment lengths tend to infinity along $\cu$. The geometric tail
bound proves convergence. For decreasing labels the metric distance
is rank difference. The limit is a lower bound by continuity of
intersection. A tuple in every label lies in the limit since its
normalized log coset count there is bounded by the distance to each
label. Thus the intersection is literal.

For a countable collection of cosets, select one tuple meeting the first
$j$ conditions for each $j$. At each depth take the largest $j\le N$
for which the chosen representative of this tuple meets those first $j$
coset conditions with normalized log coset counts at most $1/j$
after translation. Use zero when there is no such $j$. Again $j$ tends
to infinity along $\cu$, proving simultaneous membership. For an arbitrary
collection choose nested finite intersections with direction ranks
decreasing to the infimum over all finite intersections. Their common
intersection is a nonempty coset. Adjoining one further condition still
gives a nonempty intersection by the countable argument, with the same
direction rank by the infimum property. Strictness gives the same coset,
which therefore meets all conditions simultaneously.
\end{proof}

All operations just used are continuous for $d$. For example, under
the intersection with a fixed subspace or under a fixed linear map with
arithmetic graph, the directed loss $r(A)-r(A\cap B)$ cannot increase,
by modularity or rank-nullity. For inverse images the common kernel
cancels. These estimates also hold for rational matrix operations on
tuple coordinates. We use them throughout.

\subsection{Cuts and frame selectors}
Fix the basis $v,f,r_0$ of $R_N^3$. Index its eight exterior monomials
by their occupancy bits in $\{0,1\}^3$. In each component choose an
arbitrary invertible $8$ by $8$ basis matrix over $R_N$, repeated on
all $m$ slots. In the resulting tensor basis a word
$w=(w_1,\ldots,w_m)$ is retained if
\begin{equation}\label{eq:cut}
        \frac{1}{\sqrt m}\sum_{j=1}^m
                 \sum_{\ell=1}^3 a_\ell(2w_{j\ell}-1)\ \ge\ b .
\end{equation}
Here $a\in\R^3$ and $b\in\R$. Take the spans of retained words in
each component, then their product and its arithmetic label. The bases,
weights and thresholds can vary with $N$ and the component. A frame
selector fills each output component with zero or a specified input
component. Repetitions are allowed. These selectors are fixed across
depths.

Define $\cD$ as the smallest family of arithmetic labels containing the
cuts and selector graphs and closed under finite rational linear
constructions and rank limits. We include rational linear equations,
finite products, sums, intersections, rational matrix images and
inverse images. The family without the selector graphs is a subdiagram
of $\cD$. A symmetry fixing $\cD$ also fixes this smaller family.

\begin{lemma}\label{lem:dense}
Each $\cD_k$ is separable in $d$. The operators $U$ and $L$ induced by
the two one-slot changes
\[
       v\mapsto v+2f,\ f\mapsto f,\qquad
       v\mapsto v,\ f\mapsto 3f
\]
respectively, fixing $r_0$ and acting on exterior powers and then on
all tensor slots, belong to $G_{\cD}\cap\A_{\cH}$. They satisfy
$LUL^{-1}=U^3$.
\end{lemma}

\begin{proof}
A one-slot change congruent to the identity modulo two has this property
in every adapted basis. The tensor expansion of its action has no
surviving term changing $N$ or more slots. Thus only words in a strip
of width $2N\|a\|_1/\sqrt m$ about the threshold can cause a loss
of rank in \eqref{eq:cut}. For $a\ne0$, condition on all signs except
the $m$ in one direction of largest absolute weight. The strip contains
$O(N+1)$ possible values of their sum. The largest atom has mass
$O(m^{-1/2})$ by the central binomial estimate. The loss tends to zero
uniformly, also for the inverse. For $a=0$ there is no loss. Both
operators commute with every selector. Their actions preserve rank on
arithmetic labels, giving invariance under all the closure operations.
The conjugacy identity holds already in one slot.

Bases with a common binary reduction yield identical limiting cuts by
the same strip argument. The finitely many components and the ultrafilter
allow a fixed choice of binary reductions and fixed lifts. On each
component zero weights give the whole or zero component. Otherwise
normalize $\|a\|_\infty=1$. The threshold has an ultralimit in the
extended line. Infinite limits give trivial cuts by the variance bound
$\|a\|_2^2\le3$. For finite limits approximate the limiting weights and
threshold by rational ones. If parameter errors are at most $\eta$,
the variance of the difference of the two normalized random scores
is at most $3\eta^2$. The fraction of changed words is at most
$3\eta$ plus the mass in a strip of radius $\sqrt\eta+\eta$ about the
old threshold. Conditioning as before bounds the latter by
$O(\sqrt\eta+\eta+m^{-1/2})$. This proves density using rational tests
and finitely many lifts. The finite expressions on that countable
catalogue, including selector graphs, are dense by continuity.
\end{proof}

\section{A field of invisible operators}\label{sec:poly}

The following argument freezes a finite number of slots before passing
to the limit. It suffices for invertibility and avoids needing the
exact elementary divisors at growing depth.

\begin{proposition}\label{prop:field}
Every nonzero polynomial in $U$ over $\Q_2$ acts bijectively on $W$.
The induced embedding $\Q_2(t)\to\A_{\cH}$, $t\mapsto U$, sends each
nonzero element to a member of $G_{\cD}$.
\end{proposition}

\begin{proof}
Clear denominators and write $p$ for a polynomial over $\Z_2$ of degree
$d$ with leading coefficient $a_d\ne0$. We bound the normalized
logarithmic size of its stage kernel. Work on one component and fix a
prefix of $s$ slots, with $s\le m$. Each slot splits into four fixed
lines and two shear planes. On a direct summand with $h$ planes among
the first $s$ slots the action on that prefix is multiplication by
$\prod_{i=1}^h(1+2x_i)$ in the commutative algebra
\[
                R_N[x_1,\ldots,x_h]/(x_1^2,\ldots,x_h^2).
\]
Indeed the plane basis is identified with $1,x_i$. The triangular
change $y_i=x_i\prod_{j<i}(1+2x_j)$ is invertible by successive
substitution. Each $y_i^2=0$, and telescoping writes the multiplier as
$1+2\sum_i y_i$. Denote multiplication by $\sum_i y_i$ by $A_h$.
Let $V$ be the invertible action on the remaining slots.

In the grading by total $y$-degree, the map
$p((1+2A_h)\otimes V)$ increases degree by at most $d$. Its component
of degree increase $d$ is
\[
                      2^d a_d A_h^d\otimes V^d .
\]
The log size of the image is at least the sum of the log sizes of the
images of these highest components on the homogeneous input grades.
In fact, on adjoining the inputs of degree $j$ to all lower inputs,
projection to degree $j+d$ kills their predecessors. The stated
inequality follows by successive projection, including the case of a
zero target grade.

For fixed $h$, every nonzero rational minor of an integer matrix of
$A_h^d$ has a fixed finite $2$-adic valuation. In each grade choose a
nonvanishing minor of maximal rational size. After multiplication by
$2^d a_d$, that minor still has finite determinant valuation. The
adjugate identity shows that its image modulo $2^N$ contains a fixed
power of two times the target of the minor. The factor $V^d$ can be
removed by an invertible change of input. Thus the lower limit of the
normalized image length on this summand, as $N\to\infty$, is at least
$\operatorname{rank}_{\Q}(A_h^d)/2^h$, using the same zero-one
multiplication matrix over $\Q$ for $A_h$.

To estimate this rank let $A_h^*$ be the transpose on the orthonormal
monomial basis over $\R$. On grade $j$ the operator
$A_h^*A_h-A_hA_h^*$ equals $(h-2j)I$, by cancelling terms that replace
one variable by another. Hence $A_h$ is injective below the middle
grade and surjective from the middle onward by complementation and
transposition. Summing the grade nullities gives
\[
 \dim_{\Q}\ker A_h=\binom{h}{\lfloor h/2\rfloor},
 \qquad
 \dim_{\Q}\ker A_h^d\le d\binom{h}{\lfloor h/2\rfloor}.
\]
The ranks over $\R$ and $\Q$ coincide for integer matrices. Weighting
summands by their dimensions gives $H_s\sim\mathrm{Bin}(s,1/2)$ plane
slots, since the planes use four of the eight coordinates at each slot.
Consequently the upper limit of the full normalized log kernel size is
at most
\[
               d\,\mathbb E\left[
              2^{-H_s}\binom{H_s}{\lfloor H_s/2\rfloor}\right].
\]
This bound holds for each fixed $s$ and is unchanged by repeating the
action on all frame components. It tends to zero with $s$, by the
central binomial estimate and $H_s\to\infty$ in probability.

For a finite endomorphism, the kernel and cokernel have equal size.
Counting fibres and lifting modulo the cokernel as in
Lemma~\ref{lem:rank} proves bijectivity on $W$. All polynomial graphs
are arithmetic by linear constructions, as are the inverse graphs.
Each $P\in\cD$ is stable by inclusion under $p(U)$.
The arithmetic image $p(U)P$ has rank $r(P)$, so equality follows
by strictness. This also proves invariance for quotients of polynomials.
\end{proof}

In particular $U^{3^j}$ for $j\ge0$ are distinct elements of the same
field of operators. Each is conjugate to $U$ by $L^j$. This orbit will
calibrate all the rank measurements at once.

\section{A sharp estimate for projected tests}\label{sec:pencils}

An experiment uses $P\in\cD_n$ and coordinate selections
$i,o:W^n\to W^h$ and $k:W^n\to W^b$. Coordinates may repeat.
For any $T\in\A_{\cH}$ measure
\begin{equation}\label{eq:response}
 R(T)=r\bigl(k\{x\in P:o x=T^{[h]} i x\}\bigr),\qquad
                     \beta=r(iP)\le h.
\end{equation}
Thus $i$ and $o$ prescribe the inputs and outputs of the $h$ uses of
$T$. Only the coordinates selected by $k$ remain visible. All hidden
variables are existentially quantified. Every finite expression in the
old predicates and one graph has this form. Introduce a coordinate for
each intermediate variable, impose rational equations for linear maps,
use two summands for a sum and a shared coordinate for an intersection.
A graph occurrence introduces an input-output pair. All constraints
except these pairs give one old predicate $P$. The same description
works with several graph symbols.

\begin{theorem}[Projected specialization]\label{thm:budget}
For every finite $F\subset\Q_2$ the experiment \eqref{eq:response}
satisfies
\begin{equation}\label{eq:budget}
                \sum_{c\in F}|R(M_c)-R(U)|\le\beta .
\end{equation}
The same bound holds for $P$ in the closed diagram obtained by
adjoining any fixed ordinary multiplier graphs to $\cD$.
The constant one is sharp.
\end{theorem}

\begin{proof}
Use the field $K=\Q_2(U)$ of Proposition~\ref{prop:field} as scalars.
All spaces in the input, including fixed ordinary graphs, are $K$-linear.
All field elements have arithmetic graphs. For $\lambda\in K$ define
the two pencils on $P$
\[
      D(\lambda)=o-\lambda i,\qquad
      D^+(\lambda)=(D(\lambda),k).
\]
For any such map $D$ let $r(D)$ denote its image rank. By two applications
of rank-nullity,
\[
                      R(\lambda)=r(D^+(\lambda))-r(D(\lambda)).
\]
In the calculations below every change of coordinates has an
arithmetic graph, hence preserves the ranks of arithmetic labels.

\topic{One pencil.}
Write $D(t)=D_0+tD_1$. Put $s=\sup_{\lambda\in K}r(D(\lambda))$.
For a set $F$ of $l\ge1$ distinct elements of $K$, multiply an input
polynomial $x(t)$ of degree below $l$ by $D(t)$, retaining all $l+1$
output coefficients. Write $C_l$ for this coefficient map. Evaluation
on $F$ is a Vandermonde isomorphism on input lists. On the output the
kernel of evaluation injects into the top coefficient, since a
polynomial of degree below $l$ vanishing on $F$ is zero. The top
coefficient lies in $D_1 P$. Therefore
\begin{equation}\label{eq:upper}
 r(C_l)\le\sum_{\lambda\in F} r(D(\lambda))+r(D_1).
\end{equation}
Translate $t=w+z$ for any $w\in K$. In the first $l$ coefficient rows
the matrix becomes lower triangular with $D(w)$ along the diagonal.
For inputs with coefficients below $j$ zero, row $j$ has image
$D(w)P$ and vanishes on the next restricted domain. Summing these
bounds gives $r(C_l)\ge l\,r(D(w))$, hence $r(C_l)\ge ls$.
It follows that the nonnegative deficits $d(\lambda)=s-r(D(\lambda))$
sum to at most $\beta=r(D_1)$. The same holds for $D^+$, with supremum
$s^+$ and deficits $d^+$. Thus along any sequence of distinct elements
both ranks converge to their suprema.

\topic{The shared budget.}
Fix a subset $A\subseteq F$ with $j$ elements. Append to $C_l$ the
$j$ values $k x(a)$, $a\in A$. Call the enlarged map $C_{l,A}$.
Evaluation still loses at most $\beta$, since the appended outputs
are retained. Its rank after evaluation is exactly
\[
       \sum_{a\in A}r(D^+(a))+\sum_{a\in F\setminus A}r(D(a)).
\]
For the lower bound translate again to $t=w+z$. The $j$ appended
outputs use a $j$ by $l$ scalar matrix of full row rank on the list of
$k$-images of the new coefficients. Reduce the rows, choosing pivots
from \emph{highest} degree to lowest. At each pivot $p$ the readout is
$k x_p$ plus terms of lower degree, where $x_p$ is the coefficient of
$z^p$. With preceding coefficients zero, this readout and row $p$ of
the convolution give $D^+(w)x_p$. Both vanish on the next restricted
domain. The other rows give $D(w)x_p$ as before. Thus
\[
               r(C_{l,A})\ge j r(D^+(w))+(l-j)r(D(w)).
\]
Let $w$ run through distinct rational integers. Comparing with the
evaluation bound and choosing $A$ where $d^+\ge d$ gives
\[
         \sum_{\lambda\in F}\max\{d(\lambda),d^+(\lambda)\}\le\beta .
\]
The absolute error from $s^+-s$ is $|d-d^+|$ and is bounded by this
maximum. This is where the two pencils share a single budget.

\topic{Calibration.}
On the infinite sequence $U^{3^j}$ the response rank is constant.
Indeed conjugation by $L^j$ fixes $P$ and every ordinary scalar graph
and preserves arithmetic ranks. Consequently $R(U)=s^+-s$. Restricting
to ordinary multipliers proves \eqref{eq:budget}. To attain equality
take $P=W^h$ and $i=o=k=I$. The response is the fixed space. At the
identity its rank is $h$ and at the shear it is zero.
\end{proof}

\begin{corollary}\label{cor:separate}
A partial linear map with observed graph agrees with $U$ only at zero.
The same holds for central operators in $\A_{\cH}$. In either case,
for a total map $T$ the difference $U-T$ is bijective and
$d(\gph U,\gph T)=2$.
\end{corollary}

\begin{proof}
Use the graph of the map as $P$, with first and second coordinates as
$i,o$ and $k=i$. For a central operator this $P$ need only be arithmetic,
but it is $K$-linear and fixed by $L$, which suffices throughout the
proof of Theorem~\ref{thm:budget}. For distinct rational integers $a$,
the spaces of agreement with $aI$ are independent. Indeed, applying
the partial map to a shortest dependence and subtracting a scalar
multiple of it eliminates one term. Addition on any finite product of
these arithmetic subspaces is therefore injective, so the sum of their
ranks is at most one. The responses tend to zero along the positive
integers. Equation~\eqref{eq:budget} forces $R(U)=0$, so strictness gives
zero agreement space. For a total map, rank-nullity now gives full image
and the two rank-one graphs have trivial intersection.
\end{proof}

\section{Exchanging the two graphs}\label{sec:square}

Let $E$ be the union, over all experiments with $P$ from the countable
catalogue of Lemma~\ref{lem:dense}, of the sets
\[
                  \{c\in\Q_2:R(M_c)\ne R(U)\}.
\]
Each set is countable by \eqref{eq:budget}, since only finitely many
errors can exceed any positive threshold. The same $E$ works for all
old $P$, since intersection with the fixed graph constraints followed
by projection is nonexpansive in $P$.

Fix $c\notin E$ and write $C=M_c$. Let $R(S,T)$ be the rank of a finite
expression over $\cD$ using two graphs $h_1$ and $h_2$ times respectively.
For a set $F$ of $l$ distinct integers put
\[
           A_F=\frac1{l^2}\sum_{a,b\in F}R(aI,bI).
\]
Replacing $U$ by $aI$ in $R(U,C)$ and averaging costs at most $h_1/l$
by Theorem~\ref{thm:budget}, since $C$ is an ordinary parameter.
Next $R(aI,C)=R(aI,U)$ because $aI$ has old graph. Replacing this second
$U$ by $bI$ costs at most $h_2/l$. Thus
\[
                 |R(U,C)-A_F|\le (h_1+h_2)/l .
\]
Starting from $R(C,U)$ and reversing the order gives the same estimate
with the same average. Arbitrarily large $l$ give $R(U,C)=R(C,U)$.

Write $\cD[U,C]$ for the closed diagram generated by these graphs over
$\cD$. Since distances are calculated using intersections and ranks,
the syntactic swap preserves all distances, including zero. It descends
to an involution on the finite expressions and extends by continuity to
a rank-preserving involution $\sigma$ of $\cD[U,C]$. It fixes $\cD$
pointwise as a system of labels.

\section{Implementing the symmetry on vectors}\label{sec:lift}

\begin{lemma}\label{lem:lift}
Fix the arithmetic predicates of $\cH$. Suppose an isomorphism $\tau$
between two closed subdiagrams preserves finite arities, ranks,
addition, rational scalar graphs and the finite linear constructions. There is $g\in\GL_{\Q}(W)$ such that
$g^{[n]}P=\tau P$ for every source label $P$ of arity $n$.
\end{lemma}

\begin{proof}
Write $\cc=2^{\aleph_0}$. We have $|W|\le\cc$ by the sequence
description. Each nonzero unary arithmetic label $H=\widehat H$
contains a family $(v_\alpha)_{\alpha\in\{0,1\}^{\mathbb N}}$ with
the following property. If a tuple of $s$ distinct indices gives a tuple
of vectors in an arithmetic label $Q$, then $H^s\subseteq Q$. Indeed
choose a surjection of sets $E_N\to H_N$ and apply it to the input
coordinate of $\Omega_N$ indexed by the first $\lfloor\log_2 N\rfloor$
bits of $\alpha$. For each finite list the chosen coordinates are
eventually distinct and the joint image equals $H_N^s$. The coset
test proves the assertion, including distinctness by applying it to
the diagonal. Also $\tau$ respects arbitrary intersections, which are
limits of decreasing finite intersections approaching the rank infimum,
as in Lemma~\ref{lem:rank}.

Suppose a partial rational linear bijection between subspaces of size
less than $\cc$ preserves and reflects membership in all corresponding
labels on tuples from its domain. We extend it to one new vector $x$.
For a tuple $u$ of parameters from the domain write $u'$ for its image.
The positive conditions on a candidate $y$ are
\[
             (u',y)\in\tau P\quad\text{whenever }(u,x)\in P .
\]
Every finite list is solvable by projecting a conjunction onto its
parameter coordinates. The whole list therefore has a coset of
solutions $y_0+H$ by Lemma~\ref{lem:rank}. Its direction is the
intersection of the vertical subspaces of the target labels, so it
corresponds to the direction $H_0$ of the source solutions $x+H_0$.

Consider a negative condition $(u,x)\notin Q$. If the vertical
subspace $V$ of $\tau Q$ contains $H$, then no point of $y_0+H$ can
satisfy $(u',y)\in\tau Q$. Otherwise the positive list with this extra
membership would transfer back by finite projections and coset
compactness. The resulting source solution would imply $(u,x)\in Q$
since $H_0$ lies in the source vertical subspace. This handles $H=0$.

If $H\ne0$, try $y_0+v_\alpha$. For fixed $u$ of length $p$, choose
any finite list of distinct rejected indices and one offending target
label $Q'_j$ per index, $1\le j\le s$, with vertical subspace $V_j$.
Consider the arithmetic relation
\[
 (a,b,t_1,\ldots,t_s),\qquad a\in W^p,\quad b\in W,\quad
              t_j\in H,\quad (a,b+t_j)\in Q'_j .
\]
Its projection to the last $s$ coordinates contains the chosen list
by taking $(a,b)=(u',y_0)$. Hence this projection equals $H^s$.
Projection to $(a,b)$ has image rank at most $p+1$ and kernel
$\prod_j(H\cap V_j)$. Comparing ranks gives
\[
                    \sum_{j=1}^s [r(H)-r(H\cap V_j)]\le p+1 .
\]
All summands are positive. Fixing one offending label for each rejected
index, only finitely many losses exceed any given positive threshold.
Thus at most countably many indices fail for each fixed parameter tuple.
There are fewer than $\cc$ such tuples, leaving a valid choice.

Rational substitutions show that adjoining $x\mapsto y$ and extending
linearly preserves and reflects all memberships, including linear
equations. Alternating source and target extensions along enumerations
of length $\cc$, and taking unions at limit stages, gives the desired
map. At every earlier stage the span has cardinality bounded by the
larger of $\aleph_0$ and the cardinality of that stage.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exchange}]
Apply Lemma~\ref{lem:lift} to $\sigma$ and denote the implementing
map by $g$. To arrange order two, partition $\Omega_N$ into two equal
halves by the first coordinate. On either half the remaining $N-1$
free coordinates suffice for all finite readouts in the proof of the
lemma. The two restricted function quotients therefore carry copies of
the same arithmetic diagram with the same ranks and coset properties.
Indeed each finite stage label sequence gives corresponding labels,
and the index criterion in Lemma~\ref{lem:rank} is unchanged. The lift
proof, applied between spaces, identifies each half with $W$ respecting
all these labels. Restriction gives an identification $W\simeq W\oplus W$
taking each $P$ to $P\oplus P$, since joining two images changes the
larger normalized log size by at most $\log 2/\log|E_N|$.

On this direct sum the map
\[
                    J(x,y)=(g^{-1}y,gx)
\]
is an involution implementing $\sigma$ on each summand, as
$\sigma^{-1}=\sigma$. Transport it back to $W$. The graph identities
give the two conjugacies and the fixed selector graphs give commutation.
Finally $LUL^{-1}=U^3\ne U$ by Proposition~\ref{prop:field}, so $U$ is
noncentral. The centrality assertion for $M_c$ follows from
Lemma~\ref{lem:rank}. Transporting the algebra and its ranks by $J$
reverses these roles while fixing all observed labels. The separation
claim is Corollary~\ref{cor:separate}.
\end{proof}

\section{The exact orbit criterion}\label{sec:orbit}

For $P,i,o$ as in \eqref{eq:response} and $Z\in\cD_h$, suppose that
\begin{equation}\label{eq:det}
         x\in P,\quad ix\in Z \quad\Longrightarrow\quad ox\in Z .
\end{equation}
This says that $P$ predicts an output modulo $Z$ from the input modulo
$Z$ on its domain. Say that $T$ \emph{avoids observable predictions}
if for every such test
\begin{equation}\label{eq:avoid}
          x\in P,\quad ox=T^{[h]}ix\quad\Longrightarrow\quad ix\in Z .
\end{equation}

\begin{theorem}\label{thm:orbit}
For $T\in\A_{\cH}$ the following conditions are equivalent.
\begin{enumerate}
\item $T=gUg^{-1}$ for some $g\in G_{\cD}$.
\item $T^{[n]}P\subseteq P$ for every $P\in\cD_n$ in every arity,
and $T$ avoids observable predictions.
\item $R(T)=R(U)$ for all experiments \eqref{eq:response}.
\item For each catalogue experiment and each finite set $F$ of positive
integers,
\[
                   \sum_{a\in F}|R(aI)-R(T)|\le\beta .
\]
\end{enumerate}
For $T=M_c$ these conditions are equivalent to $c\notin E$ and to the
existence of the exchange involution in Theorem~\ref{thm:exchange}.
\end{theorem}

\begin{proof}
First $U$ avoids predictions. The old relation
$B=(i,o)P+(Z\times Z)$ is the pullback of a partial linear graph on
$W^h/Z$ by \eqref{eq:det}. For an operator $S$ preserving $Z$ put
\[
                 H_S=\{v:(v,S^{[h]}v)\in B\}\supseteq Z .
\]
At distinct integer scalars, the subspaces $H_{aI}/Z$ are independent
in the quotient by the same eigenvalue argument as in
Corollary~\ref{cor:separate}. Hence
$\sum_{a\in F}(r(H_{aI})-r(Z))\le h-r(Z)$.
Indeed, under addition the next $H_{aI}$ meets the previous sum
exactly in $Z$, so modularity adds its excess rank. Applying
\eqref{eq:budget} to $B$ with input visible gives $r(H_U)=r(Z)$.
Strictness gives $H_U=Z$, proving \eqref{eq:avoid}.
Conjugation by $g\in G_{\cD}$ transports these implications and
inclusions on the vectors. This proves (1) implies (2) without assuming
that $g$ preserves ranks outside the old diagram.

Assume (2). For fixed $P,i,o$ form the ascending sequence
\[
 Z_0=0,\qquad P_j=P\cap i^{-1}Z_j,\qquad Z_{j+1}=oP_j .
\]
This is a version of the second Wong sequence for a pair of maps
\cite[Section 2.2]{iqs}. Monotonicity and the rank bound $h$ give a
metric limit $Z\in\cD_h$. Continuity gives
$Z=o(P\cap i^{-1}Z)$, so \eqref{eq:det} holds. Put
$D_T=o-T^{[h]}i$. We claim
\[
                        D_T P_j=Z_{j+1}.
\]
The forward inclusion follows from invariance of $Z_j$. At $j=0$
equality is immediate. If $j>0$ and $x\in P_j$, then $T^{[h]}ix$
lies in $Z_j=D_TP_{j-1}$ by induction. Adding a preimage to $x$
puts $ox$ in $D_TP_j$, proving the claim.

Passing to the limit gives $D_T(P\cap i^{-1}Z)=Z$. Avoidance puts every
solution of $D_Tx=0$ in $P$ inside this restricted domain. Thus
\[
             r(P\cap\ker D_T)=r(P\cap i^{-1}Z)-r(Z).
\]
The right side depends only on the old experiment. The same calculation
for $P\cap\ker k$ and subtraction give the projected response. Since
$U$ satisfies (2), this proves (3).

Under (3), replacing the graph of $U$ by that of $T$ preserves all
finite expression ranks. As in Section~\ref{sec:square} this induces
an isomorphism between $\cD[U]$ and $\cD[T]$. Lemma~\ref{lem:lift}
gives (1). Equation~\eqref{eq:budget} now gives (4) from (3).
Conversely the triangle inequality bounds
$|F|\cdot|R(T)-R(U)|$ by $2\beta$ in (4), so the catalogue responses
agree. Density extends this to (3). Finally, for ordinary scalars (3)
means precisely $c\notin E$. Theorem~\ref{thm:exchange} supplies the
involution, which in turn implies (1).
\end{proof}

\subsection{Which ordinary scalars are exceptional?}

There is also a field-theoretic description. Let $\mathcal S$ consist
of \emph{all} rational endomorphisms of $W$ preserving each old label by
inclusion, in every arity. Given $Z\in\cD_h$ and $v\in W^h\setminus Z$,
define
\[
 K(v,Z)=\{a\in\Q_2:\ \forall S\in\mathcal S,\quad
 S^{[h]}v\in Z\ \Longrightarrow\ S^{[h]}M_a^{[h]}v\in Z\}.
\]
This tests what every endomorphism killing $v$ modulo $Z$ must also
kill. Restricting $\mathcal S$ to arithmetic operators would make the
test vacuous, since they all commute with $M_a$.

\begin{theorem}[Companion local field theorem]\label{thm:local}
Each $K(v,Z)$ is a countable subfield of $\Q_2$. With the intersection
and union taken over all such triples $h,v,Z$,
\begin{align*}
 B:=\{a:\gph M_a\in\cD_2\}
     &=\bigcap_{h,v,Z} K(v,Z),\\
 E   &=\bigcup_{h,v,Z}\{a\in\Q_2:a\text{ is algebraic over }K(v,Z)\}.
\end{align*}
\end{theorem}

We import this result from the companion Lean development.
In \modu{ScalarLocalSelected}, the inclusion of the observed diagram
into itself is a selection. For that selection, \modu{visible\_all}
gives the first equality, \modu{local\_countable} gives countability,
and \modu{local\_criterion} says that membership in the orbit is
transcendence over every displayed field. Taking complements and
applying Theorem~\ref{thm:orbit} gives the second equality. The
subfield construction is \modu{ScalarLocal.field} in \modu{ScalarLocalField}. A direct reason for one inclusion is useful.
Any failed avoidance test at $v=ix\notin Z$ places the scalar in
$K(v,Z)$, by applying $S$ to the witness $x$ in \eqref{eq:det}.

In particular every $2$-adic number algebraic over $\Q$ is exceptional.
The distinction between every quotient and some quotient matters.
The formulas leave open whether $B=\Q$ for this observation family,
and whether algebraicity over $B$ alone describes $E$.

\section*{Formalization and scope}

The companion source tree groups files under
\texttt{TetraStereo/Gaussian/}. The following names identify mathematical
statements and their supporting modules. The arguments here give a
paper proof up to the explicitly imported Theorem~\ref{thm:local}.
They need not follow the intermediate proofs in the formalization.
In particular, Section~\ref{sec:poly} uses a fixed prefix, and
Section~\ref{sec:pencils} uses interpolation with selected readouts.

\renewcommand{\labelitemi}{$\bullet$}
\begin{itemize}
\item \modu{ScalarIntrinsic} contains \modu{Seven.main}, the joint gap
and exchange theorem, and \modu{Seven.unconditional}, an existence
statement including the choice of ultrafilter.
\item \modu{ShearDyadicGaussian} contains \modu{shear\_polynomial}.
\modu{ScalarGaussianErrors} gives the bound and its sharpness in
\modu{rank\_errors} and \modu{attained}.
\item \modu{ScalarSevenExact} and \modu{ScalarVectorOrbit} give
\modu{exact\_exchange} and \modu{exact\_vectors}. The doubling argument
is developed in the \modu{HatDouble} files.
\item \modu{ScalarAllOperators} gives \modu{Seven.arithmetic\_orbit}
for operators with arithmetic graph. \modu{ScalarLocalApplied} and
\modu{ScalarLocalSelected} relate the exceptional set to local fields.
\end{itemize}

For the specified quotient, calibrated ranks and frame selectors,
\modu{LeastExchange} proves uniqueness of the least closed diagram
in every finite arity. The two Lean 4.37.1 projects compare nine
statements, including the ordinary-parameter bound and the lift.
All local modules passed separate kernel replay.

The result concerns rational symmetries of the specified diagram.
It supplies no involution preserving the entire original arithmetic
algebra. In fact such an involution cannot exchange a central and a
noncentral operator. The contribution claimed here is the combination
of separation, exchange and exact orbit tests for this construction.
We make no claim of priority for the general rank or interpolation
methods.

\topic{Author note.}
ChatGPT Astra is an AI collaborator. Its contributions included
mathematical exploration, proof development and manuscript drafting.

\end{document}